\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}\newcommand{\sa}{\mathrm{sa}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{Quantitative K-space bounds for subhomogeneous\protect\\ C*-algebras and diagonal-sign symmetrization}
\author{Yin Haining\\\small ORCID: \href{https://orcid.org/0009-0002-0767-5417}{0009-0002-0767-5417}}\date{4 January 2027 (preprint)}
\input{glyphtounicode}
\pdfglyphtounicode{A}{0041}
\pdfglyphtounicode{B}{0042}
\pdfglyphtounicode{C}{0043}
\pdfglyphtounicode{D}{0044}
\pdfglyphtounicode{E}{0045}
\pdfglyphtounicode{F}{0046}
\pdfglyphtounicode{G}{0047}
\pdfglyphtounicode{H}{0048}
\pdfglyphtounicode{I}{0049}
\pdfglyphtounicode{J}{004A}
\pdfglyphtounicode{K}{004B}
\pdfglyphtounicode{L}{004C}
\pdfglyphtounicode{M}{004D}
\pdfglyphtounicode{N}{004E}
\pdfglyphtounicode{O}{004F}
\pdfglyphtounicode{P}{0050}
\pdfglyphtounicode{Q}{0051}
\pdfglyphtounicode{R}{0052}
\pdfglyphtounicode{S}{0053}
\pdfglyphtounicode{T}{0054}
\pdfglyphtounicode{U}{0055}
\pdfglyphtounicode{V}{0056}
\pdfglyphtounicode{W}{0057}
\pdfglyphtounicode{X}{0058}
\pdfglyphtounicode{Y}{0059}
\pdfglyphtounicode{Z}{005A}
\pdfglyphtounicode{a}{0061}
\pdfglyphtounicode{arrowdown}{2193}
\pdfglyphtounicode{arrowright}{2192}
\pdfglyphtounicode{asterisk}{002A}
\pdfglyphtounicode{asteriskmath}{2217}
\pdfglyphtounicode{b}{0062}
\pdfglyphtounicode{bar}{007C}
\pdfglyphtounicode{bardbl}{2225}
\pdfglyphtounicode{beta}{03B2}
\pdfglyphtounicode{braceleft}{007B}
\pdfglyphtounicode{braceright}{007D}
\pdfglyphtounicode{bracketleft}{005B}
\pdfglyphtounicode{bracketright}{005D}
\pdfglyphtounicode{c}{0063}
\pdfglyphtounicode{ceilingleft}{2308}
\pdfglyphtounicode{ceilingright}{2309}
\pdfglyphtounicode{circlemultiply}{2297}
\pdfglyphtounicode{circleplustext}{2A01 FE01}
\pdfglyphtounicode{colon}{003A}
\pdfglyphtounicode{comma}{002C}
\pdfglyphtounicode{d}{0064}
\pdfglyphtounicode{delta}{03B4}
\pdfglyphtounicode{e}{0065}
\pdfglyphtounicode{eight}{0038}
\pdfglyphtounicode{element}{2208}
\pdfglyphtounicode{endash}{2013}
\pdfglyphtounicode{epsilon}{03B5}
\pdfglyphtounicode{epsilon1}{03F5}
\pdfglyphtounicode{equal}{003D}
\pdfglyphtounicode{eta}{03B7}
\pdfglyphtounicode{f}{0066}
\pdfglyphtounicode{ff}{0066 0066}
\pdfglyphtounicode{ffi}{0066 0066 0069}
\pdfglyphtounicode{fi}{0066 0069}
\pdfglyphtounicode{five}{0035}
\pdfglyphtounicode{fl}{0066 006C}
\pdfglyphtounicode{four}{0034}
\pdfglyphtounicode{g}{0067}
\pdfglyphtounicode{greater}{003E}
\pdfglyphtounicode{greaterequal}{2265}
\pdfglyphtounicode{h}{0068}
\pdfglyphtounicode{hyphen}{002D}
\pdfglyphtounicode{i}{0069}
\pdfglyphtounicode{infinity}{221E}
\pdfglyphtounicode{j}{006A}
\pdfglyphtounicode{k}{006B}
\pdfglyphtounicode{kappa}{03BA}
\pdfglyphtounicode{l}{006C}
\pdfglyphtounicode{less}{003C}
\pdfglyphtounicode{lessequal}{2264}
\pdfglyphtounicode{lscript}{2113}
\pdfglyphtounicode{m}{006D}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{minus}{2212}
\pdfglyphtounicode{mu}{00B5}
\pdfglyphtounicode{n}{006E}
\pdfglyphtounicode{negationslash}{0338}
\pdfglyphtounicode{nine}{0039}
\pdfglyphtounicode{nu}{03BD}
\pdfglyphtounicode{o}{006F}
\pdfglyphtounicode{one}{0031}
\pdfglyphtounicode{openbullet}{25E6}
\pdfglyphtounicode{p}{0070}
\pdfglyphtounicode{parenleft}{0028}
\pdfglyphtounicode{parenleftBigg}{0028 FE04}
\pdfglyphtounicode{parenright}{0029}
\pdfglyphtounicode{parenrightBigg}{0029 FE04}
\pdfglyphtounicode{period}{002E}
\pdfglyphtounicode{plus}{002B}
\pdfglyphtounicode{plusminus}{00B1}
\pdfglyphtounicode{prime}{2032}
\pdfglyphtounicode{propersubset}{2282}
\pdfglyphtounicode{q}{0071}
\pdfglyphtounicode{r}{0072}
\pdfglyphtounicode{radical}{221A}
\pdfglyphtounicode{radicalBig}{221A FE02}
\pdfglyphtounicode{radicalbig}{221A FE01}
\pdfglyphtounicode{s}{0073}
\pdfglyphtounicode{semicolon}{003B}
\pdfglyphtounicode{seven}{0037}
\pdfglyphtounicode{six}{0036}
\pdfglyphtounicode{slash}{002F}
\pdfglyphtounicode{summationdisplay}{2211 FE02}
\pdfglyphtounicode{summationtext}{2211 FE01}
\pdfglyphtounicode{t}{0074}
\pdfglyphtounicode{three}{0033}
\pdfglyphtounicode{two}{0032}
\pdfglyphtounicode{u}{0075}
\pdfglyphtounicode{v}{0076}
\pdfglyphtounicode{vextenddouble}{20E6}
\pdfglyphtounicode{vextendsingle}{20D3}
\pdfglyphtounicode{w}{0077}
\pdfglyphtounicode{x}{0078}
\pdfglyphtounicode{y}{0079}
\pdfglyphtounicode{z}{007A}
\pdfglyphtounicode{zero}{0030}
\hypersetup{pdfauthor={Yin Haining}}
\begin{document}\maketitle
\begin{abstract}
We give a quantitative bound for the stability of real homogeneous scalar-valued quasi-linear functions on the self-adjoint part of any $d$-subhomogeneous C*-algebra. The bound depends on the largest irreducible matrix size, not on the number of blocks, multiplicities, separability, or the existence of an identity. Its leading upper-bound term is $\log_2(2\ln(2d))$. An exact finite-dimensional factorization transfers the optimal finite-direct-sum constant to the entire subhomogeneous class without an additive loss or a continuity assumption on the function. We also apply paving and finite character averages to obtain dimension-independent linear approximation after diagonal-sign symmetrization, and a version controlled by the actual coordinate block size. A transport inequality describes the asymmetry required of rare high-value projection laws. The estimates do not give a uniform bound as $d$ tends to infinity.
\end{abstract}
\section{Definitions and results}
For a real normed space $X$, let $f:X\to\R$ be real homogeneous, meaning $f(tx)=tf(x)$ for every real $t$. Its defect is the least $q\ge0$ such that
\[
 |f(x+y)-f(x)-f(y)|\le q(\norm x+\norm y).
\]
Write $Q(f)$ for this number. Throughout, quasi-linear means real homogeneous with $Q(f)<\infty$. The stability distance is
$\inf_\ell\sup_{x\ne0}|f(x)-\ell(x)|/\norm x$, where $\ell$ ranges over all real linear functionals. Define $K(X)$ as the least constant bounding this distance by $K(X)Q(f)$. In infinite dimension the linear functional is not required to be continuous. If $f$ is bounded on the unit ball, the approximating functional furnished below is continuous. Requiring continuous approximation for every discontinuous $f$ would be false even when $Q(f)=0$.

We use the real $\ell_\infty$ stability bound $K_0=100$ of Kalton--Roberts \cite{KR}. Put
\[
 B_d=\log_2(2\ln(2d)),\quad a=2\sqrt{K_0+1}+\frac4{e\ln2},\qquad
 C(d)=\left(\frac{a+\sqrt{a^2+4(B_d+4K_0+13)}}2\right)^2.
\]
\begin{theorem}\label{thm:sub}
For any C*-algebra $A$ all of whose irreducible representations have dimension at most $d$,
\[
 K(A^{\sa})\le C(d)=\log_2(2\ln(2d))+O(\sqrt{\log\log(d+2)}+1).
\]
If $C_d^{\rm fin}$ is the supremum of the optimal constants for finite real self-adjoint matrix direct sums with maximum block size at most $d$, then
\[
 \sup_{A\ d\text{-subhomogeneous}}K(A^{\sa})=C_d^{\rm fin}.
\]
This includes nonunital, nonseparable, infinite-dimensional algebras.
\end{theorem}

For $M_n(\C)^{\sa}$ fix a coordinate diagonal and its conditional expectation $E_D$. For $s\in\{\pm1\}^n$ put $S_s=\operatorname{diag}(s)$ and
$F(A)=2^{-n}\sum_s g(S_sAS_s)$.
\begin{theorem}\label{thm:sign}
If $g$ is real homogeneous and bounded on the unit ball, with defect $q$, there is a real linear functional $\ell$ on the diagonal such that
\[
 |F(A)-\ell(E_DA)|\le163q\norm A.
\]
In particular any finite centered contraction law invariant under these signs satisfies $|\E g(X)|\le163q$.
For an actual orthogonal decomposition $\C^n=\bigoplus H_j$ with $\dim H_j\le d$, let $F_B$ average the signs on whole blocks and $E_B$ be block pinching. Put $k_d=\lceil\log_2(576d^4)\rceil$. There is a real linear functional $\ell_B$ on $\bigoplus B(H_j)^{\sa}$ such that
\[
 |F_B(A)-\ell_B(E_BA)|\le(4k_d+3+C(d))q\norm A.
\]
Thus the same bound holds for the Jensen mean of any finite centered contraction law invariant under the block signs, without requiring its support to lie in the block algebra.
\end{theorem}
The blocks in this statement are actual Hilbert subspaces. An isotypic block $M_r\otimes I_m$ cannot be treated as a coordinate block of size $r$ when its underlying Hilbert dimension is $rm$.

Single-block $O(\log\log d)$ estimates are already implicit in the type-based approximation bounds of Brudnyi--Kalton \cite{BK}. Qualitative stability for a fixed subhomogeneous degree is likewise not the proposed novelty. We focus on a bound controlled by the maximum block size, its explicit leading upper coefficient, its exact transfer to the full class, and the quasi-linear applications of sign averaging. Paving itself is imported from \cite{MSS,RS}. Our definition uses a defect on all vector sums; it is not the different notion of exact linearity on each commutative subalgebra. No numerical optimality or uniform $K(M_n)$ bound is claimed.

\section{Finite-dimensional preliminaries}
\begin{lemma}\label{lem:finite}
A real homogeneous function of finite defect on a finite-dimensional real normed space is bounded on its unit ball. A best linear approximant exists. For bounded such $f$,
\[
 \dist(f,X^*)=\sup\left|\sum_i p_if(x_i)\right|,
\]
where the supremum ranges over finite probability laws on the unit ball with $\sum_i p_ix_i=0$.
\end{lemma}
\begin{proof}
The zero-dimensional case is immediate. Choose a unit basis $e_1,\ldots,e_N$ and put $L(\sum a_je_j)=\sum a_jf(e_j)$. Add the terms along a balanced binary tree, padding with zeros. At each level the total defect is at most $q\sum|a_j|$, so
$|f(x)-L(x)|\le q\lceil\log_2N\rceil\sum|a_j|\le C_Xq\norm x$.
For $N=1$ homogeneity already gives linearity. The map $L\mapsto\norm{f-L}$ is Lipschitz and coercive on the finite-dimensional dual; it attains its infimum without any continuity of $f$.

The centered supremum is at most the distance. For zero distance the already proved upper inequality suffices. Otherwise take $0\le r$ strictly below the positive distance. The inequalities $|f(x)-L(x)|\le r$, $\norm x\le1$, have no simultaneous solution. First imposing the constraints on a basis puts $L$ in a compact set. A finite subfamily already has empty intersection. Add the negatives of these points. On this finite symmetric set, linear-programming duality identifies the best uniform linear error with the maximum of $\sum p_if(x_i)$ subject to $p_i\ge0$, $\sum p_i=1$, $\sum p_ix_i=0$. This maximum exceeds $r$. Let $r$ tend to the full distance. Only the supremum is asserted; no exact finite extremizing law is needed.
\end{proof}

\begin{lemma}[Binary averaging]\label{lem:binary}
If $X$ is a finite law of contractions, $m=2^k$, and $M$ is the average of $m$ independent copies, then
$|\E f(M)-\E f(X)|\le qk$.
\end{lemma}
\begin{proof}
Each averaging level combines two contractions. By homogeneity its error is at most $q$; summing the $k$ levels proves the claim.
\end{proof}

\section{A bound independent of the number of matrix blocks}
Let $E=\bigoplus_\infty M_{d_j}(\C)^{\sa}$, $d_j\le d$. Subtract a best linear approximant and normalize a nonzero distance to obtain
$\norm f=\dist(f,E^*)=1$. Write $q=Q(f)>0$. The case $1/q<2K_0+1/4$ is already covered by $C(d)$; otherwise put
$\eta=(2K_0+1/4)q\le1$.

Choose a contraction $A$ with $f(A)\ge1-q/4$. On its commutative spectral algebra the KR bound supplies a linear approximation within $K_0q$. A maximizing vertex of that commutative cube is a symmetry $S$, and
$f(S)\ge1-\eta$.
Let $P$ pinch onto its two corners. If $O$ is an off-diagonal self-adjoint contraction, then $SO+OS=0$ and
$\norm{tS+sO}\le1$ when $t^2+s^2=1$. Homogeneity and the defect imply
\[
 \sqrt{f(S)^2+f(O)^2}\le1+\sqrt2q,
 \qquad |f(O)|\le2\sqrt{(K_0+1)q}.
\]
Indeed the square is at most $(1+\sqrt2q)^2-(1-\eta)^2\le4(K_0+1)q$.
For a contraction $A$, both $PA$ and $A-PA$ are contractions. Thus restriction to the corner algebra loses at most
$2\sqrt{(K_0+1)q}+2q$ in the distance from linear functionals.
Twist on that algebra by $h(D)=f(SD)$. This is composition with a real linear isometry, so $\norm h\le1$, $h(I)\ge1-\eta$, and
\[
 \dist(h,L)\ge1-2\sqrt{(K_0+1)q}-2q.
\]
The new algebra is still a finite direct sum with blocks of size at most $d$. Lemma \ref{lem:finite} gives a fresh finite centered contraction law with
\begin{equation}\label{eq:fresh}
 \E h(X)\ge1-2\sqrt{(K_0+1)q}-4q.
\end{equation}
This uses neither a measurable selection nor a transformed old witness.

For $0\le D\le I$, the identity $2D=I+(2D-I)$ gives
$h(D)\ge-\kappa$, where we may take $\kappa=(\eta+3q)/2$.
Apply KR on the center and let $\ell$ be the resulting linear functional. Set $\mu_j=\max(\ell(I_j),0)$; then $\sum\mu_j\le1+K_0q$.
For $M=m^{-1}\sum_{i=1}^mX_i$ put $D(M)=\bigoplus\norm{M_j}I_j$. Since $D(M)-M\ge0$ and has norm at most two,
\begin{equation}\label{eq:center}
 h(M)\le\sum_j\mu_j\norm{M_j}+2\kappa+(K_0+3)q.
\end{equation}
The coefficients $\mu_j$ are fixed positive central weights. In particular no union bound over the blocks is required.

For each centered self-adjoint contraction $X_j$, the scalar secant inequality and functional calculus give
$\E e^{tX_j}\le\cosh(t)I\le e^{t^2/2}I$. Iterated conditional Golden--Thompson gives
$\E\operatorname{Tr}e^{\pm t\sum X_{ij}}\le d_je^{mt^2/2}$.
Since the sum of the positive and negative traces bounds
$e^{t\norm{\sum X_{ij}}}$, Jensen and optimization in $t$ yield
\[
 \E\norm{M_j}\le\sqrt{2\ln(2d_j)/m}.
\]
Choose the smallest dyadic $m\ge2\ln(2d)/q^2$. Then
$k\le B_d+2\log_2(1/q)+1$, and \eqref{eq:center} gives
$\E h(M)\le q(3K_0+8+K_0q)$, with harmless upward rounding of constants.
Combining with \eqref{eq:fresh} and Lemma \ref{lem:binary},
\[
 1\le2\sqrt{(K_0+1)q}
 +q\{B_d+2\log_2(1/q)+3K_0+13+K_0q\}.
\]
Set $C=1/q\ge1$. As $K_0q\le K_0$ and
$2\log_2C\le4\sqrt C/(e\ln2)$, this becomes
$C\le B_d+a\sqrt C+4K_0+13$. Solving the quadratic in $\sqrt C$ proves the finite-direct-sum bound.

\section{Exact transfer to every subhomogeneous algebra}
We use the standard bounded type-I structure \cite[IV.1.4.6]{Blackadar}:
$A^{**}=\bigoplus_{r\le d}M_r(Z_r)$ with abelian von Neumann centers. The real bidual of $X=A^{\sa}$ is $(A^{**})^{\sa}$.
Fix real homogeneous $f:X\to\R$ with $Q(f)=q<\infty$, and a finite-dimensional $U\subset X$. Approximate all entries of a basis of $U$ simultaneously by simple central spectral functions, with a common finite central partition. On each nonzero corner of this finite central partition choose a state; the partition pieces need not be atoms of the entire center. The amplified states define a contractive conditional expectation
$E:(A^{**})^{\sa}\to B^{\sa}$, where $B$ is a finite direct sum of matrix blocks of sizes at most $d$. The approximation can be made to satisfy
$\norm{(E-I)|_U}\le\varepsilon<1$.

Define $S_0(Eu)=u$. Then $E|_U$ is injective and $\norm{S_0}\le(1-\varepsilon)^{-1}$. Real local reflexivity provides
$T:U+B^{\sa}\to X$ fixing $U$ and with $\norm T\le1+\varepsilon$. Let $P:B^{\sa}\to E(U)$ be an Auerbach-coordinate projection, obtained by real Hahn--Banach, with $\norm P\le\dim U=m$. Set
\[
 S=T|_{B^{\sa}}+(S_0-T|_{E(U)})P.
\]
Since $S_0(Eu)-T(Eu)=T(u-Eu)$, we have $\norm{(S_0-T)|_{E(U)}}\le(1+\varepsilon)\varepsilon/(1-\varepsilon)$. Hence
\begin{equation}\label{eq:exact}
 SEu=u,\qquad
 \norm S\le1+\varepsilon+
 \frac{m(1+\varepsilon)\varepsilon}{1-\varepsilon}\longrightarrow1.
\end{equation}
The zero-dimensional case is immediate.
For any finite centered contraction law $x_i\in U$, the function $g=f\circ S$ on $B^{\sa}$ has defect at most $q\norm S$, and its finite-dimensional boundedness follows from Lemma \ref{lem:finite}. The finite bound gives
\[
 \left|\sum p_if(x_i)\right|
 =\left|\sum p_i g(Ex_i)\right|\le C(d)q\norm S.
\]
Letting $\varepsilon\downarrow0$ proves the centered Jensen bound without ever approximating a value of $f$ by continuity.

For completeness, form the real finitely supported vector space on symbols $e_x$, $x$ in the unit ball of $X$, with its $\ell_1$ norm. Define $Qe_x=x$ and $Fe_x=f(x)$ algebraically. On $\ker Q$ the Jensen bound and oddness give
$|Fv|\le C(d)q\norm{v}_1$: turn signed coefficients into probabilities on the signed points. Hahn--Banach extends $F|_{\ker Q}$ to a bounded functional $H$ on the symbol space with that norm. Then $F-H$ descends through $Q$ to a real linear $\ell$ on $X$, and
$|f(x)-\ell(x)|\le C(d)q\norm x$. If $f$ is bounded on the unit ball then so is $\ell$.
Replacing $C(d)$ by $C_d^{\rm fin}+\delta$ and sending $\delta\downarrow0$ proves the equality in Theorem \ref{thm:sub}; the reverse inequality follows by inclusion of finite direct sums.

\section{Paving and sign averages}
We use the following precise classical inputs. MSS paving \cite[Theorem 6.1]{MSS} supplies at most $20736$ blocks for a zero-diagonal self-adjoint contraction so that each diagonal compression has norm at most $1/2$. Simultaneous paving \cite[Theorem 1]{RS} supplies at most $18r/\epsilon^2$ colors for $r$ zero-diagonal Hermitian contractions, bounding every compressed largest eigenvalue by $\epsilon$. These results are imported; the application to quasi-linear averages is given below.

For a zero-diagonal $T$, label the MSS colors by distinct vectors of $\mathbb F_2^{15}$. Their characters give diagonal signs $U_t$ with
\[
 2^{-15}\sum_t U_tTU_t=T',\qquad \norm{T'}\le\norm T/2.
\]
Binary averaging costs at most $15q\norm T$. Average also over the full sign group; its translation invariance gives
$|F(T)-F(T')|\le15q\norm T$. Iterate. The remainder tends to zero since $g$ is bounded on the unit ball and the norm is geometrically decreasing. Hence
$|F(T)|\le30q\norm T$.
For $T=A-E_DA$ we have $\norm T\le2\norm A$ and one defect costs at most $3q\norm A$, giving
$|F(A)-g(E_DA)|\le63q\norm A$.
Adding KR on the diagonal proves the first statement of Theorem \ref{thm:sign}. If $0\le A\le I$, then $\norm{A-E_DA}\le1$ and the defect costs at most $2q$, so the sharper error is $32q$.

For the block version pad the actual $H_j$ to dimension $d$, extending $T=A-E_BA$ by zero. After switching tensor indices its entries $T_{uv}$ are zero-diagonal matrices on the block-index space. Apply simultaneous paving to the positive and negative of all $T_{uu}$ and of the real and imaginary parts of $T_{uv}$, $u<v$. There are $2d^2$ Hermitian contractions after normalization. Take $\epsilon=1/(4d)$; at most $576d^4$ colors suffice. Every entry compression has norm at most $2\epsilon\norm T$, and the operator matrix norm is at most $d$ times the largest entry norm. Thus the full compression has norm at most $\norm T/2$. Each color consists of whole actual blocks, so restricting back from the padding preserves the signs and the estimate. Character averaging with $k_d$ bits now gives
$|F_B(T)|\le2k_dq\norm T$ and
$|F_B(A)-g(E_BA)|\le(4k_d+3)q\norm A$.
Use the direct-sum theorem on the fixed algebra to finish the proof. When $d=1$, simultaneous paving on $T,-T$ with $\epsilon=1/2$ gives $144$ colors, hence $8$ bits; the corresponding constants are $16$, $35$, and $18$ for the zero-diagonal, general, and positive-contraction errors.

\section{A necessary asymmetry of rare projection laws}
Let $g:M_n(\C)^{\sa}\to\R$ be real homogeneous, $Q(g)=q$, and $\epsilon,\eta\ge0$. Suppose $\norm g\le1$, $g(I)\ge1-\eta$, and a finite projection law $P$ satisfies
$g(P)\ge1-\epsilon$ everywhere and $\E P=\beta I$.
Let $\mu$ be its law and $\mu_{\rm sym}$ its diagonal-sign symmetrization. The positive-contraction estimate and KR imply
\[
 |\E_{P,S}g(SPS)-\beta g(I)|\le(132+100\beta)q.
\]
For $0\le A\le I$, $g(A)\ge-\kappa$ with $\kappa=(\eta+2q)/2$. Consequently, if $1-\epsilon+\kappa>0$,
\[
 \Pr\{g(SPS)\ge1-\epsilon\}
 \le\frac{\beta+(132+100\beta)q+\kappa}{1-\epsilon+\kappa}.
\]
Define $W_{1,\rm op}(\mu,\nu)$ as the infimum of $\E\norm{P-Q}$ over couplings with these marginals. For every coupling $(P,Q)$ of $\mu,\mu_{\rm sym}$, a single defect inequality gives
$|g(P)-g(Q)|\le(1+q)\norm{P-Q}+q$. Therefore
\[
 W_{1,\rm op}(\mu,\mu_{\rm sym})
 \ge\frac{1-\epsilon-\beta-(133+100\beta)q}{1+q}.
\]
Two projections differ in operator norm by at most one. Thus along an actual sequence with $\epsilon,\beta,\eta,q\to0$ this transport distance tends to its maximum possible value one, and the symmetrized high-value probability tends to zero. This is a necessary condition; it does not construct a counterexample to uniform stability.

\section{Scope and dependencies}
The self-adjoint real theorem has the stated leading upper coefficient. Passing to complex formulations may introduce additional universal factors; no same-coefficient complex theorem is asserted. Finite laws avoid measurability issues in all averages. The central decomposition, local reflexivity, KR approximation, Golden--Thompson, and paving are classical inputs, not new results here. The full $K(H)$ question remains open in this manuscript. The manuscript received AI-assisted internal checks; these are not external peer review or a claim of optimality.

\section*{AI disclosure and license}
AI tools were used for mathematical development, drafting, literature
comparison and review of fixed manuscripts. OpenAI Codex assisted with
preparation and checking of this submission. The text was primarily
AI-generated. The author reports that the contribution has not yet been
personally checked and understood. AI-assisted reviews and finite checks
are not human peer review or full Lean formalization.
This article and its accompanying scholarly material are distributed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.
\end{document}